\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.94in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Link pressure and bond noise in the two-dimensional Edwards--Anderson model},pdfauthor={Yan Ru Pei},pdfkeywords={spin glass, Edwards-Anderson model, link overlap, disorder, coupled replicas}}
\newcommand{\E}{\mathbb E}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\tr}{tr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Link pressure and bond noise in the\\two-dimensional Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 11, 2026}
\begin{document}
\maketitle
\begin{center}\small\DOI{10.5281/zenodo.25113913}\end{center}
\begin{abstract}
We consider free squares at zero magnetic field and fixed positive temperature, with independent standard Gaussian or fair unit sign couplings. Suppose the mean squared site overlap stays bounded away from zero along a subsequence. Center the thermodynamic link pressure at zero coupling using any limit of the uncoupled mean link overlap on that subsequence. For either sign of the coupling, the ratio of the centered pressure to \(h^2\log^3(1/h)\) tends to infinity as the coupling magnitude \(h\) tends to zero. We also relate the repulsive slope to the loss of mean link overlap when the two disorders differ slightly. For Gaussian disorder the loss remaining as the noise goes to zero after the volume limit equals the deficit in the repulsive slope as the number of replicas tends to infinity. For signs we obtain two-sided bounds using a simultaneous change of inverse temperature. The resulting tests leave the low-temperature order question open.
\end{abstract}

\section{Introduction}

Suppose the fraction of sites where two independent samples of a spin glass agree stays away from one half in mean square. How strongly must their bonds respond to a weak coupling between the samples? We ask this for the zero-field Edwards--Anderson model on free squares in two dimensions, at any fixed positive temperature, with independent standard Gaussian couplings or independent fair signs. For samples \(\sigma,\tau\) at the same disorder on \(V\) sites, the site and link overlaps are
\[
 V^{-1}\sum_x\sigma_x\tau_x,\qquad V^{-1}\sum_{xy}\sigma_x\sigma_y\tau_x\tau_y,
\]
respectively, with each nearest-neighbor edge counted once.

Add \(u\) times the sum of link products to the Gibbs exponent. For the coupled partition function \(Z(u)\), put \(p(u)=\lim_{V\to\infty}V^{-1}\mathbb E\log[Z(u)/Z(0)]\). If the mean squared site overlap stays bounded away from zero along a sequence of squares, then for \emph{each} sign,
\[
 \frac{p(\pm h)\mp hq}{h^2\log^3(1/h)}\longrightarrow\infty
 \qquad (h\downarrow0).
\]
Here \(q\) is any limit of the uncoupled mean link overlap along a subsequence of those squares. In particular an upper bound \(p(h)+p(-h)\le C h^2\log^3(1/h)\), even along a single sequence tending to zero, would rule out site order. We do not know such a bound at low temperature.

The distinction between the two limits matters. Earlier work \cite{site} forces growth of the second derivative of the finite-volume pressure at zero. A large derivative confined to a shrinking interval can disappear from the limiting pressure. We obtain bounds at fixed nonzero coupling in terms of connected bond correlations up to distance \(h^{-1/2}\). For attraction we test a positive definite kernel against a Gaussian law chosen from the thermal covariance matrix of the bond spins. For repulsion we average the Gibbs law over small perturbations of the disorder. The resulting decrease in link overlap pays for a change of measure. Both bounds can be used after taking the volume limit.

Perturb the disorder of just one sample, mixing in independent Gaussian noise or independently refreshing each sign, with correlation \(e^{-t}\) on each bond. The loss is the decrease from the unperturbed mean link overlap, averaged over both samples and disorders. How much of this loss remains when we take the volume limit first and then let \(t\downarrow0\)? Can one read it from the pressure? For Gaussian disorder the answer to the second question is yes if one couples many replicas, averaging the link observable over all pairs. The limiting left slope, taken first at each fixed replica count, approaches the unperturbed mean minus the loss. Already for two copies the remaining loss vanishes exactly when the left slope equals the uncoupled mean. For fair signs we obtain a corresponding test at every differentiability point of the one-copy pressure in inverse temperature. At a possible corner Theorem~\ref{th:sign} gives bounds with a simultaneous change of inverse temperature by \(-2u\coth(2\beta)/k\) for \(k\) copies at inverse temperature \(\beta\). These first-derivative tests do not supply the rate required to decide site order.

\paragraph{Earlier work.}
Drossel, Bokil, Moore and Bray \cite[Sec.~IV]{DBMB} studied the response to both signs of the link coupling in three dimensions by scaling and hierarchical approximations. For the site overlap, van Enter and Griffiths \cite[Secs.~III--V]{vEG} related thermodynamic slopes to equilibrium states, and Itoi, Mukaida and Tasaki \cite[Theorem 3.2]{IMT} bounded a slope discontinuity in terms of overlap fluctuations. Here the field acts on links and the hypothesis concerns sites. The pressure bound allows the two one-sided derivatives to agree. Itoi and Sakamoto \cite[Sec.~5.2]{IS} discuss self-averaging of the uncoupled Gaussian bond overlap at almost every inverse temperature. A variance tending to zero gives no general bound on the exponential moments at fixed coupling.

For the converse we use the surface and fluctuation argument of Aizenman and Wehr \cite{AW}. In the Gaussian case Dario, Harel and Peled \cite[Proposition 7.8]{DHP} already give a quantitative boundary estimate with weights depending on a revealed portion of the disorder. We give a common block argument for the qualitative projection needed here. With signs the projection controls a logarithmic ratio under a bond flip. Its exponential explains the change of temperature in the slope test.

\section{Results}

Write \(\Lambda_L=\{1,\ldots,L\}^2\), \(V=L^2\), and let \(E\) be the \(N=2L(L-1)\) nearest-neighbor edges in the square. For \(e=xy\) write \(X_e=\sigma_x\sigma_y\), with spins in \(\{-1,1\}\). The disorder \(J_e\) is iid standard normal or iid uniform on \(\{-1,1\}\). At a fixed \(0<\beta<\infty\) the Gibbs law \(\mu_J\) assigns weight proportional to \(\exp(\beta J\cdot X)\). Use \(\av{\cdot}_J\) for Gibbs expectation, with independent replicas when needed, and \(\E\) for disorder expectation. Write \(m=\av{X}_J\) and \(C=\Cov_J(X)\). We study
\[
 B_L=\E\left\langle\left(\frac{1}{V}\sum_x\sigma_x^1\sigma_x^2\right)^2\right\rangle_J
 =\frac{1}{V^2}\sum_{x,y}\E\av{\sigma_x\sigma_y}_J^2,\qquad
 B_L\le P_L:=\frac{1}{V^2}\sum_{x,y}\E|\av{\sigma_x\sigma_y}_J|\le\sqrt{B_L}.
\]
The link pressure increment and its initial slope are
\[
 p_L(u)=\frac1V\E\log\av{\exp(u X^1\cdot X^2)}_J,\qquad
 q_L=p_L'(0)=\frac1V\E\|m\|^2 .
\]
Set \(p(u)=\lim_{L\to\infty}p_L(u)\). We prove existence below. Any cluster value \(q\) of \(q_L\) satisfies \(p(u)\ge uq\), by convexity. For \(h>0\) write
\[
 R^\pm(h)=p(\pm h)\mp hq,\qquad R_L^\pm(h)=p_L(\pm h)\mp hq_L .
\]

\begin{theorem}\label{th:response}
Suppose that \(B_L\) is bounded below by a positive constant along a sequence \(L\to\infty\). Take any cluster value \(q\) along that sequence. For both disorder laws, separately for each sign,
\begin{equation}\label{eq:main}
 \lim_{h\downarrow0}\frac{R^\pm(h)}{h^2\log^3(1/h)}=\infty,\qquad
 \int_0^{1/256}\sqrt{\frac{\log(1/h)}{R^\pm(h)}}\,dh<\infty .
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:test}
Either of the following bounds on \(p(h)+p(-h)\) implies \(B_L\to0\).
\begin{enumerate}
\item A bound of order \(h^2\log^3(1/h)\) on a sequence \(h\downarrow0\).
\item A bound of order \(h^2\log^3(1/h)(\log\log(1/h))^2\) for all sufficiently small \(h>0\).
\end{enumerate}
If \(p\) is differentiable at zero, either bound on just one of the two remainders with \(q=p'(0)\) suffices.
\end{corollary}

\subsection{Bond noise and repulsive slopes}

Independently on each edge take a noisy copy \(J^t\) of \(J\) of correlation \(e^{-t}\). For Gaussians put \(J^t=e^{-t}J+\sqrt{1-e^{-2t}}\,G\) with an independent copy \(G\). For signs retain each \(J_e\) with probability \(e^{-t}\) and draw a fresh fair sign otherwise. Put
\begin{equation}\label{eq:loss}
 D_L(t)=\frac1{2V}\E\|m(J)-m(J^t)\|^2
 =q_L-\frac1V\E[m(J)\cdot m(J^t)] .
\end{equation}
If \(Y\) is an observation of \(J\) at noise time \(t/2\), two independent draws given \(Y\) have the joint law of \((J,J^t)\). Thus the last term subtracted is the mean squared norm of \(\E[m(J)\mid Y]\) per site. Further independent noise composes by addition of times, so conditional contraction makes \(D_L\) nondecreasing with values in \([0,2]\).

Write \(\pi_L(b)=V^{-1}\E\log\sum_\sigma\exp(bJ\cdot X)\). For \(k\ge2\) define
\[
 U_k=\binom{k}{2}^{-1}\sum_{i<j}X^i\cdot X^j,\qquad
 F_{L,k}(b,u)=\frac1V\E\log\sum_{\sigma^1,\ldots,\sigma^k}
 \exp\left(b\sum_{i=1}^k J\cdot X^i+u U_k\right).
\]
The corresponding limits are \(\pi\) and \(F_k\), so \(F_k(b,0)=k\pi(b)\) and \(p(u)=F_2(\beta,u)-2\pi(\beta)\). Indeed deleting one edge costs at most \(k|b||J_e|+|u|\) in the log partition function. Tiling by free squares of side \(l\) and isolating leftover sites deletes \(O(V/l+lL)\) edges. Each isolated site contributes \(k\log 2\). For fixed \(l\), the limiting upper bound on \(|F_{L,k}-F_{l,k}|\) is therefore \(O_{b,u,k}(1/l)\). This proves convergence, also for one copy. Adding periodic seams has vanishing cost per site. For fixed \(k\) put
\[
 s_k=\partial_u^- F_k(\beta,0).
\]
In particular \(s_2=p'_-(0)\). The slopes \(s_k\) are nondecreasing in \(k\).

\begin{theorem}\label{th:normal}
For Gaussian disorder at every \(\beta>0\), the limits \(q=\lim_L q_L\) and \(D(t)=\lim_L D_L(t)\) exist for \(t>0\). With \(d=D(0+)\),
\begin{equation}\label{eq:gauss}
 d\le q-s_k\le\frac{k}{k-1}\,d,\qquad \lim_{k\to\infty}s_k=q-d .
\end{equation}
\end{theorem}

For signs we also use a slope along a line in the two parameters. Write
\[
 a=\coth(2\beta),\quad e_L=\pi_L'(\beta),\quad z_L=q_L-2ae_L,\qquad
 s_k^*=\left.\frac{d^-}{du} F_k(\beta-2au/k,u)\right|_{u=0}.
\]
Thus \(z_L\) is the finite-volume derivative on this line at zero. On any specified sequence of sizes define
\[
 d_{\rm hi}=\lim_{t\downarrow0}\limsup_L D_L(t),\qquad
 d_{\rm lo}=\lim_{t\downarrow0}\liminf_L D_L(t).
\]

\begin{theorem}\label{th:sign}
For fair signs and every \(\beta>0\), along any sequence with \(z_L\to z\),
\begin{equation}\label{eq:sign}
 d_{\rm hi}\le z-s_k^*\le 8\beta a\,d_{\rm lo}.
\end{equation}
Along any sequence with \(q_L\to q\) and \(e_L\to e\),
\begin{equation}\label{eq:ordinary}
 d_{\rm hi}\le q-s_k\le 8\beta a\,d_{\rm lo}+2a(e-\pi'_-(\beta)).
\end{equation}
At differentiability points of \(\pi\) the last term vanishes and the following are equivalent on the full sequence.
\begin{equation}\label{eq:zero}
 \liminf_L q_L=s_k
 \quad\Longleftrightarrow\quad q_L\to s_k
 \quad\Longleftrightarrow\quad d_{\rm hi}=0
 \quad\Longleftrightarrow\quad d_{\rm lo}=0 .
\end{equation}
The \(s_k^*\) are nondecreasing. All these statements hold also for the limiting slopes as \(k\to\infty\). At any \(\beta>0\), if the full sequence has \(d_{\rm hi}=0\), then \(D_L(t)\) converges at every fixed \(t>0\).
\end{theorem}

In both theorems the volume limit precedes the noise or slope limit. We take \(k\) to infinity last. A vanishing loss at zero noise gives no rate here. For comparison, \cite[Theorem 6]{site} gives \(B_L\to0\) if \(\limsup_L D_L(t)=O(t\log^3(1/t))\) along some sequence \(t\downarrow0\).

\section{The two signs of the response}

For edges \(e,f\) let \(d(e,f)\) be the minimum sup-norm distance between their endpoints. Count ordered pairs and set
\[
 A_L(s)=\E\sqrt{\frac1V\sum_{d(e,f)\le s} C_{ef}^2}.
\]
Throughout, constants \(K\) may change and can depend on the fixed temperature and law. We use two estimates from \cite[(10), (15)]{site}. For \(M=\lfloor\log_2(L^{1/2}/8)\rfloor\), \(s_j=2^{2j+2}\), and \(L\) large enough that \(M\ge1\), they give
\begin{align}
 P_L^2&\le \frac{K}{L}
 + K\left(\sum_{\substack{j=1,2,4,\ldots\\2j-1\le M}}
 \frac{j^{3/2}}{\sqrt j+A_L(s_j)}\right)^{-1},\label{eq:spatial}\\
 A_L(s)^2&\le K s^2 D_L(s^{-2})\qquad(s\ge1).\label{eq:noise}
\end{align}
The first uses the distance exponent \(1/2\) in \cite[(10)]{site}. The second will enter only for repulsion. The main comparison in this section is
\begin{equation}\label{eq:response}
 A_L(s)^2\le K\left(1+\frac{R_L^\pm(h)}{h^2}\right)
 \qquad(s\ge1,\ 0<h\le s^{-2}).
\end{equation}

\subsection{Attraction}

\begin{lemma}\label{lem:kernel}
Let \(X\) be any bounded random vector of mean \(m\) and covariance \(C\), and \(X'\) an independent copy. For \(h>0\),
\[
 \log\E e^{hX\cdot X'}-h\|m\|^2
 \ge \frac{h^2}{2}\tr\big(C^2(I+hC)^{-1}\big).
\]
\end{lemma}

\begin{proof}
Take \(T=C(I+hC)^{-1}\), \(b=(I-hT)m\), and let \(Y,Y'\) be independent Gaussians with mean \(b\) and covariance \(T\), independent of \(X,X'\). Then
\[
 (\E e^{hX\cdot Y})^2\le \E e^{hX\cdot X'}\,\E e^{hY\cdot Y'} .
\]
Indeed, truncate the exponential series and apply Cauchy--Schwarz to the expectations of the vectors with tensor components \(\sqrt{h^l/l!}\,x^{\otimes l}\). The bound \(2|x\cdot y|\le\|x\|^2+\|y\|^2\) and \(h\|T\|_{\rm op}<1\) give integrable domination.

Integrating over \(Y\) and using Jensen gives
\[
 2\log\E e^{hX\cdot Y}\ge 2h m^\top b+h^2(m^\top Tm+\tr CT).
\]
For the Gaussian pair, integrate the independent sum and difference divided by \(\sqrt2\) to get
\[
 \log\E e^{hY\cdot Y'}=h b^\top(I-hT)^{-1}b-\tfrac12\log\det(I-h^2T^2).
\]
Zero eigenvalues of \(T\) just give deterministic coordinates. Subtraction leaves \(h\|m\|^2\) from the mean terms. For an eigenvalue \(y\) of \(hC\), the corresponding eigenvalue of \(hT\) is \(x=y/(1+y)\). Since \(-\log(1-x^2)\le x^2/(1-x^2)\le xy\), at least half the trace term remains.
\end{proof}

For each edge \(e\) take \(B_e=\{f:d(e,f)\le s\}\), of size at most \(72s^2\) by counting edges at the sites in the two endpoint balls. On vectors supported there, the quadratic form of \(I+hC\) is bounded by \(1+h|B_e|\) times the squared norm, by the trace bound on the principal block of \(C\). Thus
\[
 \sum_{f\in B_e} C_{ef}^2
 =\sup_{\|v\|=1,\,\operatorname{supp}v\subset B_e}|(Cv)_e|^2
 \le (1+h|B_e|)[C^2(I+hC)^{-1}]_{ee},
\]
by Cauchy--Schwarz with \(I+hC\) and its inverse. Sum over \(e\), use Lemma~\ref{lem:kernel} at fixed disorder and apply Jensen to the square root in \(A_L\). This proves \eqref{eq:response} for attraction even without the additive constant.

\subsection{Repulsion}

Given \(J\), draw \(Y\) at noise time \(t/2\), with correlation \(r=e^{-t/2}\), and put
\[
 \bar\mu_J=\E[\mu_Y\mid J],\qquad \bar m=\E[m(Y)\mid J].
\]
Two independent samples of this mixture lose \(D_L(t)\) in mean link overlap. An entropy estimate for the mixture lets us exploit this loss even when it is small. Write \(H(\nu\mid\mu)\) for the relative entropy.

\begin{lemma}\label{lem:entropy}
For either law and \(0<t\le1\),
\begin{equation}\label{eq:entropy}
 V^{-1}\E H(\bar\mu_J\mid\mu_J)\le K\big(tD_L(t)+t^2\big).
\end{equation}
\end{lemma}

\begin{proof}
At fixed \(J\) we compare joint laws \(P,Q\) with respective spin marginals \(\bar\mu_J,\mu_J\). Passing to the spin marginal can only decrease relative entropy. Write \(f(J)\) for the one-copy log partition function at \(\beta\).

\emph{Gaussians.} Put \(\delta=1-r^2\), \(Y=rJ+\sqrt\delta G\), with \(G\) standard normal of density \(\phi\). Take the joint densities
\[
 P=\phi(G)\mu_Y(\sigma),\qquad
 Q=\mu_J(\sigma)\phi\big(G-\beta\sqrt\delta(X-\bar m)\big).
\]
The log ratio is
\[
 \beta(r-1)J\cdot X+f(J)-f(Y)+\beta\sqrt\delta G\cdot\bar m+
 \tfrac12\beta^2\delta\|X-\bar m\|^2.
\]
Average under \(P\) and over \(J\). The free energies cancel and the term in \(G\cdot\bar m\) has mean zero. Set \(\kappa=N/V-q_L\). The mean of \(J\cdot X\) is \(r\E[Y\cdot m(Y)]=r\beta V\kappa\) by integration by parts. The squared norm has mean \(N-\E\|\bar m\|^2=V(\kappa+D_L(t))\). Thus the left side of \eqref{eq:entropy} is at most
\[
 \tfrac12\beta^2\big(\delta D_L(t)+(1-r)^2\kappa\big).
\]

\emph{Signs.} Write \(Y_e=J_e(-1)^{S_e}\) with independent Bernoulli flips of probability \(\epsilon=(1-r)/2\) and product law \(\nu\). At fixed \(J\) let
\[
 w_e(X)=e^{-2\beta J_e X_e},\qquad c_e=\bar\mu_J(w_e)=\cosh(2\beta)-J_e\bar m_e\sinh(2\beta).
\]
Take \(P=\nu(S)\mu_Y(\sigma)\). Under \(Q\) first draw the spins from \(\mu_J\), then draw the flips from \(\nu\) tilted by \(\prod_e(w_e(X)/c_e)^{S_e}\), normalizing at those spins. Hence
\[
 \log(P/Q)=f(J)-f(Y)+
 \sum_e\left[S_e\log c_e+\log\big(1+\epsilon(w_e(X)/c_e-1)\big)\right].
\]
The last logarithm has nonpositive expectation under \(P\) at fixed \(J\) by Jensen. Averaging over disorder again cancels the free energies, so the entropy per site is at most \(\epsilon V^{-1}\sum_e\E\log c_e\).

Replacing \(\bar m_e\) by \(m_e(J)\) in \(\log c_e\) gives \(f(J^e)-f(J)\), where \(J^e\) flips just \(e\). Its expectation is zero. The tangent bound for the logarithm and exchangeability give
\begin{align*}
 g_e(J)&=\frac{-J_e\sinh(2\beta)}{\cosh(2\beta)-J_em_e(J)\sinh(2\beta)},\\
 \E\log c_e&\le\E[g_e(J)(m_e(Y)-m_e(J))]\\
 &=\tfrac12\E[(g_e(J)-g_e(Y))(m_e(Y)-m_e(J))].
\end{align*}
The denominator is at least \(e^{-2\beta}\), so the slope is bounded and Lipschitz in the mean at fixed sign. Splitting on \(S_e\) bounds this by \(K(\E|m_e(Y)-m_e(J)|^2+\epsilon)\). The squared differences sum in expectation to \(2VD_L(t/2)\le 2VD_L(t)\). Restoring the factor \(\epsilon\le t/4\) proves \eqref{eq:entropy}.
\end{proof}

The variational lower bound for the log moment against \(\bar\mu_J^{\otimes2}\) now gives
\[
 R_L^-(h)\ge hD_L(t)-2V^{-1}\E H(\bar\mu_J\mid\mu_J)
 \ge(h-2Kt)D_L(t)-2Kt^2.
\]
Here each replica draws its own noisy environment given \(J\). Take \(t=h/(4K+1)\), so \(h-2Kt\ge h/2\) and \(t^{-1/2}\ge s\). By monotonicity of \(A_L\) and \eqref{eq:noise},
\(A_L(s)^2\le K' D_L(t)/t\), proving \eqref{eq:response} for repulsion.

\subsection{Passage to the limiting pressure}

\begin{proof}[Proof of Theorem~\ref{th:response} and Corollary~\ref{cor:test}]
Pass to the stated subsequence with \(q_L\to q\). Since \(P_L\ge B_L\), the sum in \eqref{eq:spatial} stays bounded. For fixed dyadic \(j\) let \(a_j=\limsup_L A_L(s_j)\) on this subsequence, finite by the ball count. Taking the lower limit on each finite prefix gives
\[
 \sum_{j=1,2,4,\ldots}\frac{j^{3/2}}{\sqrt j+a_j}<\infty .
\]
Consequently \(a_j/j^{3/2}\to\infty\) and \(\sum_j j^{3/2}/a_j\) converges on the tail. For \(s_{2j}^{-2}\le h\le s_j^{-2}\), taking the large-box limit in \eqref{eq:response} yields \(R^\pm(h)\ge h^2(a_j^2/K-1)\). On each such interval \(\log(1/h)\) is comparable to \(j\), and the length in logarithmic measure is \(4j\log 2\). Thus the quotient in \eqref{eq:main} tends to infinity, and the integral on each late interval costs at most \(K'j^{3/2}/a_j\). Positivity on the remaining compact interval follows by convexity from positivity near zero and \(R^\pm(0)=0\).

Each remainder is bounded above by their sum \(p(h)+p(-h)\). The sequence bound in the corollary contradicts the limit in \eqref{eq:main}, and the uniform bound makes its integral dominate a multiple of \(\int^\infty dx/(x\log x)\), with \(x=\log(1/h)\). If \(p\) is differentiable then every supporting slope is \(p'(0)\).
\end{proof}

\section{Slopes and conditional projections}

\subsection{The variational bound}

For \(c=0\) or, for signs, \(c=a\), consider the pressure along \(b=\beta-2cu/k\). Its increment at \(u\) is a normalized log moment under the original product law of the \(k\) copies, averaged over \(J\). The observable multiplied by \(u\) is the pair average of
\[
 X^i\cdot X^j-cJ\cdot(X^i+X^j).
\]
For \(k+1\) copies the pair average equals the average of the \(k\)-copy expressions obtained by omitting one copy at a time. Convexity of the exponential and permutation symmetry bound its moment above by the \(k\)-copy moment. Taking logs, averaging, passing to the limit and dividing by \(u<0\) proves monotonicity of the left slopes. They are bounded by the per-site mean absolute bound \(2+4|c|\E|J_e|\).

Test the same moment against the product of \(k\) copies of the mixture in Lemma~\ref{lem:entropy}. The expected energy per site of each draw is \(r e_L\), where \(e_L=\pi_L'(\beta)\), since \(\E[J\mid Y]=rY\). Writing \(r=e^{-t/2}\), we have for \(u<0\)
\begin{equation}\label{eq:var}
 \frac{F_{L,k}(\beta-2cu/k,u)-k\pi_L(\beta)}{u}
 \le q_L-2ce_L-D_L(t)+2c(1-r)e_L+
 \frac{kK(tD_L(t)+t^2)}{|u|}.
\end{equation}
If \(q_L-2ce_L\) converges along a sequence, take the lower limit over those volumes, then \(t\downarrow0\), then \(u\uparrow0\). The negative sign of \(D_L\) selects its upper limit. This proves the first inequalities in \eqref{eq:sign} and \eqref{eq:ordinary}, and in \eqref{eq:gauss} once the Gaussian limits are established.

\subsection{A block estimate in two dimensions}

For the reverse bounds we compare log partition functions after revealing part of the disorder. In the Gaussian case the key mechanism of testing against functions of the revealed field occurs in \cite[Proposition 7.8 and proof of Theorem 3]{DHP}. The argument below treats both laws by comparing surface costs to the fluctuations of projections onto independent blocks, following the rounding principle of \cite{AW}.

Take square tori \(T_j\) with sides tending to infinity. Use two systems on each torus. Each system either uses the torus or divides it deterministically into free square tiles of a common side tending to infinity and dividing the torus side. The two tilings may differ. For system \(i=1,2\), let \(f_{i,j}\) be its random log partition function divided by its fixed number \(k_i\) of replicas, with no division by volume. Use parameters \(b_{i,j}\to\beta,\ u_{i,j}\to0\), taking \(u_{i,j}=0\) for one copy. Edges between tiles are absent. Write
\[
 W=f_{1,j}-f_{2,j}.
\]
For Gaussians write \(J=rY+\sqrt{1-r^2}\,G\) with independent standard Gaussian fields, \(0\le r<1\). For signs write \(J=YG\) coordinatewise with independent fields of fair signs \(Y\) and iid signs \(G_e\) of mean \(0<r<1\). Attach each rightward and upward edge to its tail. For a set \(A\) of sites let \(G_A\) be the residual variables attached to them, and define
\[
 Z_A=\E[W\mid Y,G_A]-\E[W\mid Y].
\]

\begin{lemma}\label{lem:block}
For any fixed \(r\) as above, if \(x\) is uniform on the torus independently of the fields, then \(\E Z_{\{x\}}^2\to0\).
\end{lemma}

\begin{proof}
For an \(n\)-square \(A\) with uniform anchor \(x\) put \(U_{j,n}=Z_A/n\). Compute the projections at each fixed anchor before averaging it. We first show for constants independent of \(n\) that
\begin{equation}\label{eq:tail}
 \limsup_j\E\big[(|U_{j,n}|-K)_+^2\big]\le C_0/n,\qquad
 \limsup_j\E U_{j,n}^4\le C_1 .
\end{equation}
Delete the \(4n\) crossing edges in both systems. The exterior then cancels from \(Z_A\). The combined cost is at most \(C_A=B\sum_{e\in\partial A}(1+|J_e|)\) for a fixed \(B\). For fixed \(n\), the fraction of anchors with an internal seam in either tiling tends to zero. On all other anchors the two interior log partition functions divided by replica counts agree at \((\beta,0)\). Thus their difference tends to zero in \(L^4\), uniformly there, by the cost of the changes of parameters on at most \(2n^2\) edges. On exceptional anchors its fourth moment is bounded at fixed \(n\), by comparison to isolated sites. The centered interior contribution therefore vanishes in \(L^4\) for each fixed \(n\).

The remaining absolute cost is bounded by
\(\E[C_A\mid Y,G_A]+\E[C_A\mid Y]\).
Each term at fixed anchor has mean \(4nB(1+\E|J_e|)\), variance \(O(n)\) by conditional contraction and independence of the bonds, and fourth norm \(O(n)\). This proves \eqref{eq:tail} with \(K=8B(1+\E|J_e|)\).

If the conclusion fails, extract a diagonal subsequence on which \(\E U_{j,n}^2\to v_n\) for every \(n\), with \(v_1>0\). Put \(v=\sup_n v_n<\infty\). For \(n=lm\) split \(A\) into \(l^2\) squares \(A_i\) of side \(m\). Given \(\mathcal H=(Y,x)\), the variables \(B_i=Z_{A_i}/m\) are independent and centered. Each has the unconditional law of \(U_{j,m}\). The projection of \(U_{j,lm}\) onto \((\mathcal H,G_{A_i})\) is \(B_i/l\), whence
\begin{equation}\label{eq:block}
 S=l^{-1}\sum_i B_i,\qquad
 \E|U_{j,lm}-S|^2=\E U_{j,lm}^2-\E U_{j,m}^2 .
\end{equation}

Let \(g\) be a smooth nonnegative nonzero function compactly supported in \((K+1,K+2)\). Put \(\tau^2=l^{-2}\sum_i\E[B_i^2\mid\mathcal H]\), and let \(Z\) be an independent standard normal. Then
\[
 \left|\E g(S)-\E g(\tau Z)\right|\le C_{g,m}/l
\]
for \(j\) large at fixed \(m,l\). Indeed, conditionally replace the summands one by one by independent centered normals of matching conditional variances. Taylor expansion about the remaining sum cancels terms through degree two. Each expected remainder is bounded by a constant times \(l^{-3}\E|B_i|^3\), by conditional Jensen for the normal term. Now use \eqref{eq:tail}.

For fixed \(m,l\), \(\E\tau^2\to v_m\) and \(\limsup_j\E\tau^4\le C_1\) by Jensen. If \(v_m\ge v/2\), for large \(j\) the mean of \(\tau^2\) is at least \(v/3\) and its second moment at most \(2C_1\). The portions below \(v/12\) and above \(24C_1/v\) each contribute at most \(v/12\) to the mean. Hence a uniformly positive probability lies in this compact interval away from zero, giving \(\E g(\tau Z)\ge c_0>0\) independently of \(m,l\). On the other hand \eqref{eq:tail} gives \(\limsup_j\E g(U_{j,lm})\le C_g/(lm)\). Use \eqref{eq:block}, send \(j\) and then \(l\) to infinity, and obtain
\(c_0\le\|g'\|_\infty\sqrt{v-v_m}\).
Taking \(v_m\) arbitrarily close to \(v\) contradicts this bound.
\end{proof}

\subsection{The one-edge tests}

In the Gaussian case let \(m_{i,e}\) be the marginal mean of \(X_e\) in any copy of system \(i\), set to zero on absent edges. Conditional integration by parts in an outgoing residual gives
\[
 \E[G_e Z_{\{x\}}\mid Y]=\sqrt{1-r^2}\,\E[b_{1,j}m_{1,e}-b_{2,j}m_{2,e}\mid Y]
\]
at fixed \(x\). The two residuals are conditionally orthonormal. Lemma~\ref{lem:block}, \(b_{i,j}\to\beta>0\), and boundedness therefore give
\begin{equation}\label{eq:project}
 \frac1{|T_j|}\sum_e \E\big(\E[m_{1,e}-m_{2,e}\mid Y]\big)^2\longrightarrow0 .
\end{equation}
Here \(|T_j|\) counts sites. In this test the factor \(1-r^2\) precludes taking \(r=1\).

For signs let \(\Delta_e f=f(J^e)-f(J)\), zero for an absent edge. Conditional on \(Y\), let \(\delta_e\) be the difference of the means of \(W\) given \(G_e=1\) and \(G_e=-1\), in that order. The one-coordinate projection has conditional variance \((1-r^2)\delta_e^2/4\) and \(\E[\Delta_e W\mid Y]=-r\delta_e\). Orthogonality for the two outgoing edges and Lemma~\ref{lem:block} give
\begin{equation}\label{eq:flip}
 \frac1{|T_j|}\sum_e \E\big(\E[\Delta_e f_{1,j}-\Delta_e f_{2,j}\mid Y]\big)^2\longrightarrow0 .
\end{equation}
The projected quantity is now a log ratio. A linear test on the residual sign does not return the marginal bond mean directly.

\section{Gaussian disorder}

\begin{proof}[Proof of Theorem~\ref{th:normal}]
We first give the temperature rounding argument for this case, cf.~\cite[Sec.~2(b)(iii)]{AW}. Suppose \(d'=\pi'_+(\beta)-\pi'_-(\beta)>0\). Choose differentiability points \(b_j^\pm\to\beta\) on the respective sides. By trapping derivatives between secants at each point, choose tori growing fast enough that the corresponding one-copy pressure derivatives converge to \(\pi'_\pm(\beta)\). Apply Lemma~\ref{lem:block} to these two torus systems with \(r=0\), so \(G=J\). For either edge \(e\) outgoing from a fixed site \(x\), translation and axis symmetry and Gaussian integration by parts give
\[
 \E[(J_e^2-1)Z_{\{x\}}]=\E[J_e\partial_{J_e}W]
 =\tfrac12\left(b_j^+(\pi^{\rm per}_{T_j})'(b_j^+)
              -b_j^-(\pi^{\rm per}_{T_j})'(b_j^-)\right)
 \longrightarrow\beta d'/2 .
\]
This contradicts the lemma by Cauchy--Schwarz. Thus \(\pi\) is differentiable. Integration by parts on free squares gives the usual energy identity, cf.~\cite[(5.4)]{IS},
\[
 q_L=N/V-\pi_L'(\beta)/\beta\longrightarrow q=2-\pi'(\beta)/\beta .
\]
Here and below, convergence of finite convex functions gives convergence of derivatives at a differentiability point by bounding them between secants.

Fix \(t>0\) and \(r=e^{-t/2}\). Given any two sequences of free square sizes tending to infinity, compare the one-copy tilings on tori of common multiple side using the same \(J\). In each system the squared norm of the conditional mean, averaged over \(Y\) and divided by the torus volume, is exactly \(q_L-D_L(t)\) for its tile size \(L\). Indeed absent edges contribute zero and the residuals outside each tile have no effect. By \eqref{eq:project} the difference of the norms tends to zero. This is the Cauchy criterion for \(q_L-D_L(t)\), proving existence of \(D(t)\). Monotonicity gives \(d\), so \eqref{eq:var} gives \(d\le q-s_k\).

For the reverse bound, fix \(k\) and take negative differentiability points \(u_j\uparrow0\) for \(F_k(\beta,\cdot)\). Choose free sizes \(L_j\to\infty\) with
\[
 v_j=\partial_u F_{L_j,k}(\beta,u_j)\to s_k,\qquad
 \partial_b F_{L_j,k}(\beta,u_j)\to k\pi'(\beta).
\]
The second assertion follows by fixed \(b\)-secants and
\(\left|F_{L,k}(b,u)-k\pi_L(b)\right|\le2|u|\).
Let \(M_j=V^{-1}\sum_e\E m_{j,e}^2\) for the marginal means in these coupled systems, with \(N,V\) at size \(L_j\). At each edge the variance of the sum of the \(k\) bond spins equals
\(k+k(k-1)\av{X_e^1X_e^2}-k^2m_{j,e}^2\).
Gaussian integration by parts therefore yields
\[
 \partial_b F_{L_j,k}(\beta,u_j)=k\beta\big(N/V+(k-1)v_j-kM_j\big),
 \qquad M_j\longrightarrow\frac{q+(k-1)s_k}{k}.
\]
Compare these systems to the untilted ones on identical tiles. By \eqref{eq:project}, the squared norm per site of the conditional means again tends to \(q-D(t)\). Projection contracts the norm, so \(q-D(t)\le(q+(k-1)s_k)/k\). Let \(t\downarrow0\) and rearrange. This gives \eqref{eq:gauss}, taking \(k\to\infty\) last.
\end{proof}

\section{Fair signs}

Write \(C_0=\cosh(2\beta)\), \(S_0=\sinh(2\beta)\), so \(a=C_0/S_0\). In a free square put
\[
 \xi_e=\Delta_e f_0=\log(C_0-S_0J_em_e)
\]
for the one-copy log partition function \(f_0\) at \(\beta\). As before, take \(r=e^{-t/2}\) and reveal \(Y\). Two independent disorders \(J,J'\) conditional on \(Y\) have correlation \(e^{-t}\). Denote their log ratios at a marked edge by \(\xi,\eta\) and put \(M=\E[\xi\mid Y]\).

\subsection{From the projected log ratio to the slope}

The ratio \(e^\xi\) is affine in the signed bond mean. In particular
\begin{equation}\label{eq:compare}
 \left|\frac1{VS_0^2}\sum_{e\in E}\E\Var(e^{\xi_e}\mid Y)-D_L(t)\right|\le2t .
\end{equation}
Indeed the variance divided by \(S_0^2\), in expectation, is half the expected squared difference of \(J_e m_e(J)\) and \(J'_e m_e(J')\). Removing the signs changes it by at most \(2\mathbb P(J_e\ne J'_e)=1-e^{-t}\le t\).

For the two-copy calculation we need the Jensen gap \(H_e=\E e^{2\xi}-\E e^{2M}\). Simultaneously flipping \(Y_e,J_e,J'_e\) preserves the law and negates \(\xi,\eta,M\). Hence by the tangent bound for \(\cosh\) and conditional independence,
\begin{align*}
 0\le H_e&=\E[\cosh(2\xi)-\cosh(2M)]\\
 &\le 2\E[(\xi-M)\sinh(2\xi)]\\
 &=\E[(\xi-\eta)(\sinh(2\xi)-\sinh(2\eta))].
\end{align*}
Writing \(w=\xi-\eta\), the last expression is \(\E[2w\cosh(\xi+\eta)\sinh w]\), whereas by the same symmetry
\[
 \E\Var(e^\xi\mid Y)=\tfrac12\E(e^\xi-e^\eta)^2
 =\E[\cosh(\xi+\eta)(\cosh w-1)].
\]
The ratio \(2w\coth(w/2)\), extended by continuity at zero, is even and increasing for \(w>0\) since \(\sinh w\ge w\). As \(|w|\le4\beta\), we obtain
\begin{equation}\label{eq:gap}
 \frac{1}{VS_0^2}\sum_{e\in E}H_e\le 8\beta a\big(D_L(t)+2t\big).
\end{equation}

We now prove the upper bound in \eqref{eq:sign} for \(k=2\). On the given sequence of sizes choose \(u_j<0\) tending to zero with \(b_j=\beta-au_j\), so that the directional derivatives of \(F_{L_j,2}\) along the line tend to \(s_2^*\). To do this along the entire sequence, choose negative differentiability points of the limiting line pressure increasing to zero. Hold each point until the finite derivatives at the next point are within the reciprocal of its index of their limit for all remaining sizes. This is possible by convex secants.

Let \(f_j\) be half the random log partition function of the two-copy system at \((b_j,u_j)\). Write \(m_{j,e}\) for a marginal bond mean and \(v_{j,e}\) for the mean pair product there. With \(C_j=\cosh(2b_j), S_j=\sinh(2b_j)\), a common flip gives
\[
 w_{j,e}=\exp(2\Delta_e f_j)
 = C_j^2-2C_j S_j J_e m_{j,e}+S_j^2 v_{j,e}.
\]
The link tilt itself is unchanged by the flip. The ratios have bounded logarithms, so conditional Jensen, \eqref{eq:flip} on identical tiles, and Cauchy--Schwarz give at each fixed \(t>0\)
\[
 \frac1V\sum_{e\in E}\E w_{j,e}
 \ge \frac1V\sum_{e\in E}\E \exp(2\E[\xi_e\mid Y])+o(1).
\]
The left side is \(C_0^2 N/V+S_0^2 s_2^*+o(1)\), since the directional derivative averages \(v_{j,e}-2aJ_e m_{j,e}\) per site. The corresponding sum of \(\E e^{2\xi_e}\) per site is \(C_0^2 N/V+S_0^2 z_L\). Subtract and use \eqref{eq:gap}, then take the lower limit in volume and let \(t\downarrow0\). This proves \(z-s_2^*\le8\beta a\, d_{\rm lo}\). Monotonicity in \(k\) and \eqref{eq:var} now give \eqref{eq:sign} for all \(k\).

For \(u<0\) the change in the difference quotient on replacing \(\beta\) by \(\beta-2au/k\) equals \(-2a/k\) times a \(b\)-secant of \(F_k(\cdot,u)\) between these two temperatures. Trap it using fixed outer endpoints \(\beta\pm\delta\), send \(u\uparrow0\), then \(\delta\downarrow0\). Since \(F_k(b,0)=k\pi(b)\), this gives
\[
 s_k-2a\pi'_+(\beta)\le s_k^*\le s_k-2a\pi'_-(\beta).
\]
Combining the upper bound here with \eqref{eq:sign} and the ordinary variational bound gives \eqref{eq:ordinary}. All bounds persist in the increasing limits of the slopes.

\subsection{Full sequences}

An energy comparison lets us pass from one subsequence with vanishing loss to the whole sequence at differentiability points. Put
\[
 G_L(t)=\frac1V\sum_{e\in E}\E\exp(\E[\xi_e\mid Y]).
\]
For each \(t>0\) this has a limit \(G(t)\). Indeed compare any two free tile sizes on a common torus as in the Gaussian proof, using \eqref{eq:flip}. The exponential is Lipschitz on the range of the projected log ratios. The average including absent edges is \(G_L(t)+2/L\), since their ratios are one. This proves the Cauchy property and also gives the same limit if the temperatures \(b_L\) tend to \(\beta\). Further degradation of \(Y\) and Jensen show that \(G(t)\) is nonincreasing. Put \(e_*=(2C_0-G(0+))/S_0\).

Taylor expansion at \(M\) puts \(\E e^\xi-\E e^M\) between \(\tfrac12 e^{\pm2\beta}\E\Var(\xi\mid Y)\), using the smaller factor for the lower bound. For two conditional draws the ratio of the squared differences of \(\xi\) and of \(e^\xi\) lies between \(e^{-4\beta}\) and \(e^{4\beta}\) whenever they differ. By \eqref{eq:compare},
\[
 \tfrac12 S_0^2 e^{-6\beta}(D_L(t)-2t)
 \le C_0N/V-S_0 e_L-G_L(t)
 \le\tfrac12 S_0^2 e^{6\beta}(D_L(t)+2t).
\]
Consequently on every sequence where \(e_L\to e\),
\begin{equation}\label{eq:energy}
 \tfrac12 S_0 e^{-6\beta}d_{\rm hi}
 \le e_*-e\le\tfrac12 S_0 e^{6\beta}d_{\rm lo}.
\end{equation}
In fact \(e_*\ge\pi'_+(\beta)\). Choose \(b_L\downarrow\beta\) through differentiability points slowly enough that \(\pi_L'(b_L)\to\pi'_+(\beta)\). Use the nonnegative Jensen gap at \(b_L\) and the common limit \(G(t)\), then send \(t\downarrow0\).

At differentiability \(e_L\to\pi'(\beta)\). If \(\liminf_L q_L=s_k\), a subsequence tends to \(s_k\) and has zero upper loss by \eqref{eq:ordinary}. Then \eqref{eq:energy} gives \(e_*=\pi'(\beta)\), hence zero upper loss on the full sequence. Conversely zero upper loss forces all cluster values of \(q_L\) to equal \(s_k\) by \eqref{eq:ordinary}. Equation~\eqref{eq:energy} also makes vanishing lower and upper losses equivalent. This proves \eqref{eq:zero}, including for the limiting slope. Convexity of \(\pi\) leaves at most countably many temperatures outside this argument.

Finally suppose \(d_{\rm hi}=0\) on the full sequence at any \(\beta>0\). On common tori with the same \(J\), compare each \(e^{\xi_e}\) to \(\exp(\E[\xi_e\mid Y])\) at a small fixed noise time \(\delta>0\). By the Lipschitz and variance comparisons above, the expected squared error per site summed over edges is at most \(e^{8\beta}S_0^2(D_L(\delta)+2\delta)\). The two projected approximations have vanishing mean squared distance per site by \eqref{eq:flip} as both tile sizes tend to infinity. Next let \(\delta\downarrow0\). On common edges \(m_e=J_e(C_0-e^{\xi_e})/S_0\), and the fraction of exceptional seams tends to zero. Thus the two fields of actual means, extended by zero, have vanishing mean squared distance per site. The same holds at \(J^t\) for any fixed \(t>0\). The triangle inequality applied to \eqref{eq:loss} makes \(\sqrt{D_L(t)}\) Cauchy. This completes Theorem~\ref{th:sign}.\hfill\(\square\)

The essential distinction for the order problem is between a jump and a rate. Even equality of every repulsive slope with the limiting uncoupled mean leaves open the size of the pressure remainder and the speed at which the noise loss tends to zero.

\end{document}